\documentclass[11pt,a4paper,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{[<030B730F81DAFBBEA0977E362F47B875><030B730F81DAFBBEA0977E362F47B875>]}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,xurl}
\usepackage[textwidth=158mm,textheight=233mm,headheight=14pt,headsep=16pt]{geometry}
\definecolor{ink}{HTML}{144866}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Ke Yu},pdftitle={Three-point bounds and rigidity for triangle-free strongly regular graphs}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\op}{\mathrm{op}}

\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\fn}[1]{\lVert#1\rVert_{\mathrm F}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{\mbox{Hexagon:#1}}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\allowdisplaybreaks[2]
\newcommand{\Sy}{\mathcal S}
\newcommand{\kb}{\mathcal K}

\newcommand{\ccite}[1]{\cite[#1]{RowCdlL}}
\title[Three-point bounds and rigidity]{Three-point bounds and rigidity for triangle-free strongly regular graphs}
\author{Ke Yu}
\thanks{Preprint, version 1.0-rc1. ORCID \href{https://orcid.org/0009-0005-8320-6534}{0009-0005-8320-6534}.}
\date{}
\begin{document}
\begin{abstract}
We construct sharp three-point certificates for the least-eigenvalue
embeddings of all connected triangle-free strongly regular graphs
other than complete bipartite graphs. This addresses Conjecture~1.2 of
Cohn, de Laat and Leijenhorst, who proved geometric optimality by
a separate trace argument. In dimension at least three our
certificates use only angular orders zero, one and two. The sign
condition holds on the entire cube of allowed inner products. The
main step is to perturb a kernel that distinguishes coincident
points so that a polynomial can replace the coincidence indicator
without changing the bound.
We also prove infinitesimal rigidity
and a quantitative converse. For all integers $d\ge2$ and $n>2d$,
if the sum of the positive deviations of the inner products
over ordered pairs above the root of the trace equation is at
most $10^{-12}/n$, a graph with the prescribed parameters exists.
The Frobenius distance of the Gram matrix to its embedding is
at most four times this sum. No graph uniqueness is assumed.
\end{abstract}
\maketitle
\section{Introduction}

For unit vectors in $\R^d$, call an upper bound on their
off-diagonal inner products a \emph{ceiling}. Write $A(d,s)$ for the
maximum size of a code at ceiling $s$, and $\rho(d,n)$ for the least
ceiling possible with $n$ points. A code is optimal if it attains
$\rho(d,n)$. Its size is then $A(d,\rho(d,n))$ in the cases
considered here. We use ambient dimension throughout.

A connected triangle-free strongly regular graph gives a spherical
code by projecting its coordinate vectors onto the eigenspace for
the smallest eigenvalue and normalizing. Cohn, de Laat and Leijenhorst
\ccite{Conjecture~1.2} asked whether the three-point bound proves
optimality for each such code, with the complete bipartite graphs
excluded. See also Boyvalenkov, Cherkashin and Dragnev
\cite[arXiv version, Conjecture~4.2]{BCD}. There are two quite different aspects of
this question. The known examples admit individual proofs.
Furthermore, Theorem~1.3 in version 2 of \cite{RowCdlL} proves
geometric optimality in general and identifies all optimal codes
with graph embeddings. Their argument counts closed walks of length
three by taking the trace of a cube. Implementing such an argument
in a three-point bound still requires a positive kernel, with the
correct sign constraints even when two of the three arguments
coincide. We give such a kernel.

\begin{theorem}\label{thm:main}
Let $G$ be a connected triangle-free strongly regular graph
other than a complete bipartite graph. Let $n$ be its order, $d$
the multiplicity of its least eigenvalue and $s$ the larger of
the two off-diagonal inner products in the corresponding embedding.
Then the three-point bound proves
\[
 A(d,s)=n,\qquad \rho(d,n)=s.
\]
For $d\ge3$ the reduced polynomial bound \ccite{(3.1)} is sharp
at finite degree. Angular orders $0,1,2$ suffice, and the sign
test on distinct points holds on $[-1,s]^3$. The circle uses the
usual two-point bound or, equivalently here, the three-point test
on realizable triples.
\end{theorem}

The convention on strongly regular graphs excludes complete and
edgeless graphs. The same formula of degree $O(\log n)$ applies to
all graph parameters off the circle. In Appendix~\ref{sec:small}
we give an independent construction of degree at most five for
the six cases with positive restricted eigenvalue one or two.
Earlier proofs of
these examples include \cite{Petersen,RowCdlL}. We use rotation
invariance throughout. No symmetry is assumed of a competing code.
Liao and Yu \cite[Theorem~8]{LY} study a related cubic bound
for two prescribed inner products. Here the allowed products of
a competitor range over the entire interval $[-1,s]$.

Our second result, Theorem~\ref{thm:rigidity}, gives
infinitesimal rigidity and a linear stability estimate. The error is measured by the sum of all positive deviations
above a prescribed ceiling. We allow these errors to be concentrated
on a single pair. The trace cube first bounds how much
the two distances can change. Triangle-freeness then controls
the loss under projection of matrices supported on edges,
turning a square-root error into a linear one. This argument is uniform
over all possible parameters. It does not require a list of
graphs or even feasibility of the parameters. The first-order
criterion for the six individual cases of Table~\ref{tab:small}
also follows from Canli's census \cite[Table~4, Section~3.6,
Theorems~2.4 and~3.13]{Canli}.

For clarity we isolate the scalar equation behind the certificate.
For $n>2d$ put $\mu=n/d$. The trace equation is
\begin{equation}\label{eq:rowthreshold}
 (t+ns)^3+(n-d-1)t^3+d(t-\mu)^3=0,\qquad t=1-s .
\end{equation}
The left side is negative at zero, positive at one and strictly
convex on $[0,1]$, as two differentiations show. Thus it has
a unique positive root there. Although the equation comes from
graphs, the proof of Proposition~\ref{prop:rowreduced} takes
$n$ real and makes no assumption that a graph exists.

\section{The polynomial bound}\label{sec:rowreduced}
For unit vectors $x,y,z$ put
\[
 u=x\cdot z,\qquad v=y\cdot z,\qquad w=x\cdot y,\qquad
 U=w-uv,\qquad R=(1-u^2)(1-v^2).
\]
Let $\Sy$ denote averaging over the six permutations of $u,v,w$.
Let $P_j^D$ be the zonal Gegenbauer polynomial for the unit sphere
in dimension $D$, normalized to have value one at one. For
$d\ge3$ set
\[
 Q_j(u,v,w)=R^{j/2}P_j^{d-1}(U/\sqrt R).
\]
This denotes the polynomial continuation when $R=0$. In particular
$Q_0=1$, $Q_1=U$, $Q_2=((d-1)U^2-R)/(d-2)$. A three-point
kernel of degree at most $r$ is a finite sum
\begin{equation}\label{eq:gramform}
 F=\sum_{j=0}^r\sum_i \Sy\big[f_{ij}(u)f_{ij}(v)Q_j(u,v,w)\big],
 \qquad \deg f_{ij}\le r-j .
\end{equation}
This is the factorized version of the matrix constraints in
\ccite{(3.1)}. We call $j$ the angular order. For each anchor $z$,
before symmetrizing, the summands are positive semidefinite
kernels in $x,y$ by the spherical harmonic addition theorem.
We will often use $w=uv+Q_1$ and
\begin{equation}\label{eq:q2}
 w^2-\frac1d=\frac d{d-1}(u^2-1/d)(v^2-1/d)
 +2uv Q_1+\frac{d-2}{d-1}Q_2 .
\end{equation}

The reduced bound minimizes $1+F(1,1,1)$ under
\begin{align}\label{eq:signs}
 3F(u,u,1)&\le-1 &&(-1\le u\le s),\\
 F(u,v,w)&\le0 &&(u,v,w\in[-1,s],\ U^2\le R).\nonumber
\end{align}
Indeed the nonnegative sum over all ordered triples of a code of
size $L$ is at most $L F(1,1,1)-L(L-1)$ on separating out
coincidences. Throughout, the word degree concerns the kernel.
The proof of its sign may use any exact method. In particular no
particular sum-of-squares relaxation for the sign test is built
into the definition.

\subsection{Triple distributions}
View the domain as three disjoint parts for $s<1$. They consist of
$(1,1,1)$, permutations of $(u,u,1)$ with $u\in[-1,s]$, and the
distinct-point domain of \eqref{eq:signs}. For a symmetric
nonnegative measure $\Lambda$ on their union write
\[
 \delta(u)=\mathbf 1_{\{u=1\}},\qquad Z=\Lambda[\delta(u)\delta(v)],
 \quad p_0[f]=\Lambda[f(u)\delta(v)],\quad L=p_0[1],\quad Y=\Lambda[1].
\]
The notation $\Lambda[f]$ means integration. An actual code
contributes its ordered triples divided by its size, so $Z=1$,
$L$ is its size and $Y=L^2$. For the reduced problem impose
$Z=1$ and $\Lambda[F]\ge0$ for all \eqref{eq:gramform} through the
degree in question. Such a measure gives a lower bound $L$ on
the value of the program, since every feasible kernel satisfies
\[
 0\le\Lambda[F]\le F(1,1,1)-(L-1).
\]
The original bound \cite[Section~4, Theorem~4.2]{RowBV} permits
additional terms in the certificate. In the distribution
formulation one also requires
\begin{equation}\label{eq:BVextra}
 p_0[P_j^d]\ge0\quad(1\le j\le r),\qquad
 \begin{pmatrix}1&L-1\\ L-1&Y-2L+1\end{pmatrix}\succeq0.
\end{equation}
The lower right entry is the mass of triples in which the two
points other than the anchor both differ from the anchor. This
explains the normalization. The graph codes satisfy all these tests. Our upper bounds do not
use the nonlinear identity $\Lambda[f(u)]=L p_0[f]$ of actual codes.

\begin{lemma}\label{lem:separate}
Fix $s<1$ and a degree $r$. If no nonzero nonnegative symmetric
measure with the kernel tests of degree $r$ satisfies $L\ge nZ$,
the reduced bound is strictly less than $n$, also for some
slightly larger ceiling.
\end{lemma}

\begin{proof}
Take the image of the symmetrized point masses under the map
recording the moment matrices of \eqref{eq:gramform} together
with $L-nZ$. Its convex hull is compact because the three parts
of the domain are compact and disjoint. It is disjoint from
the product of the semidefinite cones and the nonnegative ray.
Strict separation gives a kernel $F$ and a scalar $c\ge0$ such
that $\Lambda[F]+c(L-nZ)<0$ on every orbit. The all-equal orbit
forces $c>0$. Thus $F/c$ satisfies both inequalities
\eqref{eq:signs} strictly with objective below $n$. Compactness
gives persistence under a small increase of the ceiling.
\end{proof}

\section{One polynomial certificate for the whole family}\label{sec:poly}
Take an integer $d\ge3$ and a real number $n>2d$. Let $s$ be
the positive root of \eqref{eq:rowthreshold}. Write
\begin{equation}\label{eq:genpar}
 \begin{gathered}
 \mu=n/d,\quad t=1-s,\quad r=t+ns,\quad
 a=(\mu-t)/r,\quad b=s+a,\quad k=r/b,\quad m=n-1-k,\\
 p=t/b,\quad \ell=(\mu-t)/b,\quad \nu=\ell-p,\qquad
 \alpha=(\mu-3t/2)/n,\quad\lambda=(\mu-2t)/n .
 \end{gathered}
\end{equation}
Thus $\ell>p>0$ and $\lambda>0$. Expanding the cubic and then
substituting $a$ gives
\begin{align}
 n^2s^3+3ns^2t-2t^3+3t\mu-\mu^2&=0,\label{eq:traceid}\\
 \lambda a&=s^2+2ts/n .\label{eq:edgeid}
\end{align}
These relations imply
\begin{equation}\label{eq:inverse}
 k=p\ell+\nu,\quad k(k-1)=m\nu,\quad a=\ell/k,\quad
 s=\frac{\nu}{(p+1)k},\qquad
 d=\frac{(p+1)(k-p)k}{\nu(\ell+p)} .
\end{equation}
Indeed $(\mu-2t)b=s(ns+\mu)=rb-t(\mu-t)$ gives the first
identity and $s/b=\nu/(k+\ell)$. Use $ns=b(k-p)$ and $t=bp$
to obtain the others.

\begin{proposition}\label{prop:rowreduced}
Suppose $p\ge1$. There is a polynomial kernel satisfying
\eqref{eq:signs} with $F(1,1,1)=n-1$. Only angular orders
$0,1,2$ are used, and the distinct-point sign holds on all of
$[-1,s]^3$. The mixed sign is strict except at $-a,s$.
A normalized triple distribution attaining $L=n$ is unique
if it exists, with off-diagonal masses per point $k,m$ at
$-a,s$, respectively. Every smaller ceiling has reduced
bound strictly less than $n$ with the same degree limit.
\end{proposition}

Throughout the proof $p\ge1$. In particular $k>1$, $m>0$,
$0<a<1$, $s\le a/2$, $b\le1$ and $s\le1/4$.
For the last inequality use $k=p^2+(p+1)\nu$. The certificate
uses two small matrices followed by a correction that controls
the signs at repeated points.

\subsection{A representation of the triangle count}
For a real function $D$ put
\[
 \phi(u)=1-nD(u),\quad
 R_0(u)=(u^2-\mu D(u),u,\phi(u))^\T,\quad R_1(u)=(u,1)^\T .
\]
We momentarily allow $D$ to be discontinuous. Put
\begin{gather*}
 A=1+4\alpha,\quad B=-3s/2,\quad C=3s(s-\lambda),\qquad
 S=\begin{pmatrix}A&B\\ B&C\end{pmatrix},\\
 T=\begin{pmatrix}
  1+2\alpha d/(d-1)& B & -\alpha(d+1)/(d-1)\\
  B & C & 3s\lambda/2\\
  -\alpha(d+1)/(d-1)& 3s\lambda/2 & 2\alpha/(d-1)-s^3
 \end{pmatrix}.
\end{gather*}
Consider the following expression in orders zero through two,
with $U=w-uv$ and $R=(1-u^2)(1-v^2)$ as before:
\begin{equation}\label{eq:k0}
 \kb_0(D)=\Sy\left[
 R_0(u)^\T T R_0(v)+U R_1(u)^\T S R_1(v)
 +2\alpha\left(U^2-\frac R{d-1}\right)\right] .
\end{equation}
Crucially $T$ need not be positive semidefinite.

Write $\Pi=(s-u)(s-v)(s-w)$ and
$B_0=\mu^2-n^2s^3$, $\kappa=(B_0-2t^3)/n$.
Equation~\eqref{eq:traceid} gives
$n\kappa=t(3ns^2+3\mu-4t^2)>0$.
For arbitrary $D$, we have the identity
\begin{equation}\label{eq:baseidentity}
 \kb_0(D)=-\Pi+
 \Sy\big[D(u)(-\kappa-3t(v-s)^2)+B_0 D(u)D(v)\big].
\end{equation}
To see this, first expand at $D=0$, obtaining $-\Pi$.
The coefficient of $D(u)$ before symmetrization, including
the equal contribution with $u,v$ exchanged, is
$-2(\mu,0,n)T(v^2,v,1)^\T$. Its quadratic and linear terms
are $-3tv^2+6tsv$, and its constant term is
$-\kappa-3ts^2$ by \eqref{eq:traceid}.
The coefficient of $D(u)D(v)$ is $(\mu,0,n)T(\mu,0,n)^\T=B_0$.
Set $D=\delta$ and $T_s(u)=s-u+t\delta(u)$.
On the three parts of the domain \eqref{eq:baseidentity} gives
\begin{equation}\label{eq:delta}
 \kb_0(\delta)=\kappa\Sy[n\delta(u)\delta(v)-\delta(u)]-
 T_s(u)T_s(v)T_s(w).
\end{equation}
The product in \eqref{eq:delta} is the contribution of a triangle
to the trace cube. The expression has the desired signs
on all three parts. However, $\delta$ is not polynomial, and
the mixed constraint is tight on the entire interval.

\begin{remark}\label{rem:nocut}
A direct interpolation of the indicator has an obstruction.
Suppose $D$ is polynomial with $D(1)=1$, $D(s)=0$, and try to
use $\kb_0(D)/\kappa$ without changing anything else. At $(u,s,s)$,
\eqref{eq:baseidentity} requires $D(u)\ge0$ for $u$ close to $s$
from below. On the other hand
\[
 3\kb_0(D)(u,u,1)+\kappa
 =D(u)\big[2(n-1)\kappa+t^3-3t(u-s)^2+B_0D(u)\big].
\]
The bracket is positive near $s$, forcing $D$ to vanish on
an interval. This contradicts $D(1)=1$.
\end{remark}

\subsection{Correcting the scalar block and the mixed sign}
Put $c=-B/A$, $\eps=3\lambda/2$, $H_0=1-a/2$. We use the
following column vectors:
\[
 U_0=\begin{pmatrix}-1\\s-a\\as\end{pmatrix},
 \qquad V_0=\begin{pmatrix}-a\\(1+a)c-2s\\s^2\end{pmatrix},
 \qquad W_0=\begin{pmatrix}1\\-c\\-\lambda\end{pmatrix}.
\]
Define
\[
 f(u)=U_0^\T R_0(u)=(s-u)(u+a)+t(1+a)D(u),\qquad
 h(u)=(u+a)f(u),
\]
using $\mu=nas+t(1+a)$. With $f,h$ depending on $D$, set
\begin{align}
 \mathcal L(D)&=\Sy\big[
  U f(u)(v-c)+f(u)V_0^\T R_0(v)+h(u)W_0^\T R_0(v)
 \big]\label{eq:mixed}\\
 &=\Sy\big[f(u)\{(s-v)(s-w)+2t(s-u)D(v)\}
       -\lambda h(u)\big].\nonumber
\end{align}
To check the second line, factor out $f(u)$. The terms in
$uv^2$ and $cuv$ cancel, and the remaining term $(c-s)(v-w)$ averages to zero.
The coefficient of $D(v)$ is
$a\mu-ns^2-(u+a)(\mu-n\lambda)=2t(s-u)$ by \eqref{eq:edgeid}.
For $D=\delta$ we have $f(1)=h(1)=0$. Evaluating separately
on distinct and repeated labels gives
\begin{equation}\label{eq:mixdelta}
 \mathcal L(\delta)=\Sy[u+a]\,T_s(u)T_s(v)T_s(w)
       -\lambda\Sy[h(u)] .
\end{equation}
In the mixed orbit $v=1$ forces $w=u$, and in the symmetrization
the correction containing $D(v)$ cancels the terms with exactly
one of $v,w$ equal to one.

\begin{lemma}\label{lem:two}
For $p\ge1$, $\ell>p$ with parameters \eqref{eq:inverse},
\[
 S\succeq0,\qquad
 X:=T+\frac{\eps}2(U_0V_0^\T+V_0U_0^\T)
          -\frac{3H_0}4W_0W_0^\T\succ0 .
\]
The first matrix has rank one at $p=1$, and rank two otherwise.
\end{lemma}
\begin{proof}
We give a coefficient check with only two indeterminates.
Set $p=1+x$, $\ell=pz$, $z=1+y$, so $x\ge0$, $y>0$.
Use the following polynomials:
\[
 \begin{array}{lll}
 r_0=(p+1)z-1, & D_*=(p+1)r_0(r_0-1), & L_*=z^2-1,\\
 R_*=y(2z-1), & J_*=D_*+2R_*,& G_*=D_*-L_* .
 \end{array}
\]
Then
\[
 d=\frac{D_*}{L_*},\quad
 \alpha=\frac{R_*}{2D_*},\quad\lambda=\frac{y^2}{D_*},
 \quad s=\frac{y(r_0-1)}{D_*},\quad a=\frac z{r_0},
 \quad A=\frac{J_*}{D_*} .
\]
All denominators and $G_*$ are positive.
Form the integer polynomial matrix
$Z_*=32 D_*^5G_*J_*^2 X$. The following table gives the
expansion data for the required polynomials. The last column
is the least exponent of $x$ occurring.
\begin{center}
\begin{tabular}{lrrrr}
\hline
Polynomial & $\deg_x$ & $\deg_y$ & Positive terms & Least exponent\\
\hline
$4D_*^3\det S$ &5&6&20&1\\
$(Z_*)_{11}$ &24&16&389&0\\
$\det (Z_*)_{\{1,3\},\{1,3\}}$ &42&31&1185&0\\
$\det Z_*$ &62&47&2519&0\\
\hline
\end{tabular}
\end{center}

Every nonzero coefficient is positive. In table order, the
monomials $xy^4,y^8,y^{16},y^{26}$ occur, giving lower bounds
on the closed orthant. To reproduce the calculation, multiply $T,U_0,V_0,W_0$ respectively by
\[
 2D_*^3G_*,\quad D_*^2,\quad 2D_*^2 J_*,\quad 2 D_* J_* .
\]
Denote these polynomial arrays by primes. Compute
\[
 Z_*=16D_*^2J_*^2 T'
    +12y^2G_*J_*(U'_0(V'_0)^\T+V'_0(U'_0)^\T)
    -3(2D_*-z(p+1)(r_0-1))D_*^2G_* W'_0(W'_0)^\T.
\]
Use ordinary convolution of coefficient arrays, adding the two
exponents separately in each product. For diagonal entries
$f,g,l$ and upper off-diagonal entries $b,i,j$ in row order,
the last three rows check $f,fl-i^2,fgl+2bij-fj^2-gi^2-lb^2$.
The short implementation in \texttt{parameters.py} uses just
integer arithmetic. The result follows by Sylvester's criterion
in coordinate order $1,3,2$.
\end{proof}

Now take
\begin{equation}\label{eq:comb}
 \kb(D)=\kb_0(D)+\eps\mathcal L(D)+\Sy\left[
 \frac{\eps^2}{4A}U f(u)f(v)
 +\frac{\eps\lambda}{2H_0}h(u)h(v)\right].
\end{equation}
For polynomial $D$ this belongs to the cone \eqref{eq:gramform}.
At order zero complete the square on $h$, leaving the matrix
$X$ on the coordinates of $R_0$ since
$\eps H_0/(2\lambda)=3H_0/4$.
At order one the coefficient functions are
\[
 \sqrt A\,(u-c)+\frac{\eps}{2\sqrt A} f(u),
 \qquad \sqrt{C-B^2/A} .
\]
At order two the positive multiple of $Q_2$ is unchanged.
This explains why the singularity of $S$ at $p=1$ causes no loss.

\subsection{Signs on the full cube}
Use $D=\delta$ for now. Then
$0\le h\le H_0$ and $f^2\le(1+s)h$ on $[-1,s]\cup\{1\}$.
Indeed, on $[-1,-a]$ we have
$h\le(1+s)(1-a)^2\le1-a$, and on $[-a,s]$ the maximum
is $4b^3/27\le4/27$.

To bound the order-one correction outside the Gram domain
we use a simple observation. For arbitrary $z_1,z_2,z_3\in\R$
and $u_1,u_2,u_3\in[-1,1]$,
\begin{equation}\label{eq:cube}
 \sum_{\rm cyc} z_i z_j(u_k-u_i u_j)\le\sum_i z_i^2 .
\end{equation}
Fix the $z_i$. The difference is affine in each $u_i$
separately, so check just the vertices. For a positive product
of the three signs the left side vanishes, and for a negative
product the difference equals $(\sum_i u_i z_i)^2$.
Taking $z_i=f(u_i)$ proves
$\Sy[U f(u)f(v)]\le\Sy[f(u)^2]$.

Since $\eps\le1/2$, $b\le1$, $A\ge1$ and $s\le1/4$, we have
$1-\eps b\ge1/2$ and
$\eps\lambda/2-\eps^2(1+s)/(4A)\ge\eps\lambda/32$.
By \eqref{eq:delta}, \eqref{eq:mixdelta}, \eqref{eq:cube} and
$2h(u)h(v)\le H_0(h(u)+h(v))$ we obtain
\begin{equation}\label{eq:withslack}
 \kb(\delta)\le
 \kappa\Sy[n\delta(u)\delta(v)-\delta(u)]
 -\tfrac12 T_s(u)T_s(v)T_s(w)
 -\frac{\eps\lambda}{32}\Sy[h(u)] .
\end{equation}
This holds on all three parts of the domain, with the full
cube allowed for distinct labels.

\subsection{Removing the coincidence indicator}
Choose an integer $j\ge0$ such that
\[
 2(5/8)^j\le\min\{1,\eps\lambda/(64J_0)\},\qquad
 J_0=\kappa+2B_0+200 .
\]
Use
\begin{equation}\label{eq:kernel}
 D_j(u)=\frac{(s-u)(u+a)^2}{(s-1)(1+a)^2}
          \left(\frac{1+u}{2}\right)^j,\qquad
 F=\kb(D_j)/\kappa .
\end{equation}
The polynomial $D_j$ equals one at one and satisfies
$|D_j-\delta|\le2(5/8)^j h$ on the domain of interest, with
$h$ still evaluated at $\delta$. In particular $|D_j|\le1$.
By \eqref{eq:baseidentity}, the second line of \eqref{eq:mixed}
and \eqref{eq:comb},
\[
 |\kb(D_j)-\kb(\delta)|\le J_0\Sy[|D_j(u)-\delta(u)|]
 \le\frac{\eps\lambda}{64}\Sy[h(u)] .
\]
For the first bound one can use $|U|\le2$, $|s-u|\le5/4$,
$|f|\le6$ and $|h|\le12$ at both choices of $D$.
Under the replacement, $f$ and $h$ change by at most two
and four times $|D_j-\delta|$, respectively.
In each product change one factor at a time, using
$\eps\le1/2$, $\lambda<1/3$, $A\ge1$ and $H_0\ge1/2$.

Thus \eqref{eq:withslack} with the coefficient $1/32$ replaced
by $1/64$ holds for $\kb(D_j)$ on the left side, leaving the
right side evaluated at $\delta$. This proves the two required
signs. At $(1,1,1)$ evaluation gives $F=n-1$. The certificate
has degree at most $j+4$ since the largest radial degrees
in orders zero, one and two are bounded by $j+4,j+3,0$.

A shorter cutoff is available. With $T_j$ the Chebyshev
polynomial of the first kind one can replace the last power
in $D_j$ by
\[
 \frac{T_j((2u+1-s)/(1+s))}{T_j((3-s)/(1+s))}
\]
and $2(5/8)^j$ by $2\cdot4^{-j}$ throughout. Indeed the
numerator has modulus at most one on $[-1,s]$.
The denominator is at least $4^j/2$ since its argument is at
least $11/5$ and $(11+\sqrt{96})/5>4$. Also
$(1-s)(1+a)^2\ge(1-a/2)(1+a)^2\ge1$.
The same sign and equality arguments apply with this factor.

\subsection{What equality forces}
Let a nonnegative measure satisfy the kernel tests and $L=nZ$.
Equality in the integrated version of \eqref{eq:withslack} with
the cutoff forces
\[
 \Lambda[h(u)]=0,\qquad \Lambda[T_s(u)T_s(v)T_s(w)]=0 .
\]
Consequently all three coordinates lie in $\{1,-a,s\}$, and
the triple $(-a,-a,-a)$ is absent. In this argument the coefficient
of $\Sy[h(u)]$ after the cutoff is still strictly negative.
A measure with $Z=0$ has no repeated-point part. For any
nonzero such measure at equality the scalar square with
$\phi=1$ on its support would have positive integral, which
is impossible. We can therefore normalize $Z=1$.

On the three possible coordinates, $D_j=\delta$. The matrix $X$
is positive definite, so the order-zero
bilinear form $[f,g]=\Lambda[f(u)g(v)]$ has $\phi$ and the
identity function in its nullspace. Polynomials of degree two
interpolate arbitrary values on the support. Thus for every
function $g$ there,
\[
 \Lambda[g(v)]=n p_0[g],\qquad
 \Lambda[u g(v)]=0 .
\]
In particular $p_0[u]=0$, so the masses at $1,-a,s$ are
$1,k,m$. The two-coordinate matrix has rank at most one,
and its row for $u=1$ is $p_0$. Hence the matrix is
$p_0p_0^{\T}$. The masses with a repeated label are known.
Of the four possible symmetric types on distinct labels, the
one with three entries $-a$ is absent. The others follow
successively from the two-coordinate masses at
$(-a,-a),(-a,s),(s,s)$. This proves uniqueness.
All these deductions apply at the degree of \eqref{eq:kernel}.
When the mass $m$ is positive, a smaller ceiling cannot attain
equality. Lemma~\ref{lem:separate} therefore gives strictness.
We next exhibit the improvement explicitly.

For an actual code the vanishing of the first two coordinates
of $R_0$ in this bilinear form gives $p_0[u]=0$ and
$p_0[u^2]=\mu$, by pairing with $D_j(v)$.
These are precisely the zero centroid and scalar frame
conditions, by expanding the squared norm of the sum of the
points and the squared Frobenius norm of the frame operator
minus $\mu I$.

\subsection{An explicit certificate at every smaller ceiling}
\label{sec:tighten}
The degree need not increase when the ceiling decreases.
Fix $-1\le s'<s$ and write $\Delta=s-s'$. After the cutoff,
\eqref{eq:withslack} gives
\[
 3F(u,u,1)\le-1-c_1(s-u)(u+a)^2,\qquad
 F(u,v,w)\le-c_2(s-u)(s-v)(s-w)
\]
for $u,v,w\in[-1,s]$, where $c_1=\eps\lambda/(32\kappa)$
and $c_2=1/(2\kappa)$. The first coefficient uses both copies
of $h(u)$ on the repeated orbit. Set
\[
 g(u)=2u+a-1,\qquad J=\Sy[g(u)g(v)],\qquad
 \eta=\min\{c_1\Delta/4,c_2\Delta^3/9\}.
\]
Then $J$ is an order-zero ray, $|J|\le9$ on the cube
$[-1,1]^3$, and
\[
 J(1,1,1)=(1+a)^2,\qquad
 3J(u,u,1)=4(u+a)^2-(1+a)^2.
\]
Consequently
\[
 F'=\frac{F+\eta J}{1+\eta(1+a)^2}
\]
satisfies \eqref{eq:signs} at $s'$. Indeed the mixed error
$4\eta(u+a)^2$ is absorbed by $c_1(s-u)(u+a)^2$, and the
distinct-point error $9\eta$ by $c_2\Delta^3$. The objective is
\[
 1+F'(1,1,1)=n-\frac{(n-2)\eta(1+a)^2}{1+\eta(1+a)^2}<n .
\]
This proves the strict bound in Proposition~\ref{prop:rowreduced}.

\section{Graph parameters}\label{sec:graphs}
We prove Theorem~\ref{thm:main}. Let the strongly regular
parameters be $(n,k,0,\nu)$. Thus the graph has valency $k$,
adjacent vertices have no common neighbors, and nonadjacent
distinct vertices have $\nu$ common neighbors. Write $A_G$ for
its adjacency matrix and $J$ for the matrix of ones. Then
\[
 A_G^2=kI+\nu(J-I-A_G),\qquad k(k-1)=\nu(n-1-k).
\]
Connectedness gives $\nu>0$. If $\nu=k$ the two vertices of
each nonedge have identical neighborhoods, giving the excluded
complete bipartite case. The restricted eigenvalues are therefore
$p,-\ell$ with $0<p<\ell$, $\ell-p=\nu$ and
$k=p\ell+\nu$. Both occur, since otherwise the off-diagonal
entries of $A_G$ would all agree.

As in \ccite{Theorem~1.3}, put
\begin{equation}\label{eq:graphpar}
 b=\left(p+\frac{k-p}{n}\right)^{-1},\quad
 s=\frac{b(k-p)}n,\quad t=bp=1-s,\quad a=b-s .
\end{equation}
The matrix $G=tI+sJ-bA_G$ has diagonal one and is $b(p+\ell)$
times the orthogonal projection onto the least eigenspace.
Taking traces gives $\mu=n/d=b(p+\ell)$. In particular
\[
 a=\frac{\ell}{k},\qquad s=\frac{\nu}{(p+1)k},\qquad
 d=\frac{(p+1)(k-p)k}{\nu(\ell+p)} .
\]
These formulas follow by substituting
$n=1+k+k(k-1)/\nu$. The inner products are $-a$ on edges and
$s$ on nonedges, with $0<a<1$ and $0<s<1/2$. Here
$k-\ell=p(\ell-1)>0$ and any edge has disjoint neighborhoods,
so $n\ge2k$. The bound on $s$ also follows directly from
\eqref{eq:graphpar} for $p\ge1$. The only case $p<1$ is
the pentagon as checked below.

Since $2(k-p)/n<1\le\nu$, we have $\mu>2$. Taking the trace
of $(tI+sJ-G)^3=b^3 A_G^3$ gives \eqref{eq:rowthreshold} by
triangle-freeness. Also $a=(\mu-t)/(t+ns)$ since $t+ns=bk$.
If $p$ is irrational, the restricted multiplicities are equal.
The trace of $A_G$ gives $k=(n-1)\nu/2$, whence $\nu=1$ because
$k<n-1$. Now $k(k-1)=k$, so $k=2,n=5$. Otherwise both
restricted eigenvalues are integers as rational algebraic integers.

The neighbors of a vertex have common mutual inner product
$s$, so their Gram matrix is positive definite. Consequently
$k\le d$. Outside the pentagon, $p\ge1$ and
$d\ge k=p^2+(p+1)\nu\ge3$, so
Proposition~\ref{prop:rowreduced} applies.
The graph gives equality, and the proposition excludes smaller
ceilings for the same size. This proves Theorem~\ref{thm:main}
in all dimensions $d\ge3$.

More explicitly, put $m_0=\lceil\log_2 n\rceil$. Degree
$19+9m_0$ suffices in~\eqref{eq:kernel}. Indeed $n\ge 2d+1$
gives $\lambda\ge1/(nd)\ge n^{-2}$. Also $B_0\le n^2$ and
$\kappa\le n$, so $J_0\le n+2n^2+200\le8n^2$ since $n>6$.
Taking $j=3(5+3m_0)$ gives
\[
 2(5/8)^j\le 2\cdot4^{-(5+3m_0)}
    \le \frac{1}{512n^6}
    \le \min\{1,\eps\lambda/(64J_0)\}.
\]
Here $(5/8)^3\le1/4$ and $\eps\lambda\ge n^{-4}$.
With the Chebyshev factor of Section~\ref{sec:poly} we can
take $j=5+3m_0$ directly, so degree $9+3m_0$ suffices.
Both constructions have coefficients rational in the graph parameters.

\subsection{The pentagon}
When $d=2$ the transverse space is one-dimensional. Here
$s=(\sqrt5-1)/4$ and $a=(\sqrt5+1)/4$. The polynomial
\[
 G(u)=\frac{5(u-s)(u+a)^2}{(1-s)(1+a)^2}
\]
has constant Fourier coefficient one and positive coefficients
in orders one through three as a polynomial in $\cos\theta$.
In fact, with $u=\cos\theta$,
\[
 G(u)=1+2\cos\theta+
 (1+1/\sqrt5)\cos(2\theta)+(1-1/\sqrt5)\cos(3\theta).
\]
The ordinary two-point bound is
sharp since $G(1)=5$ and $G\le0$ on $[-1,s]$.

For an explicit three-point version put
$\eta(u)=G(u)((1+u)/2)^q$ and use
\[
 F=\tfrac15\Sy\left[G(w)-1+(1-\eta(u))(1-\eta(v))\right].
\]
On the circle the Fourier addition formula writes
$\cos(j\theta_{xy})$ as
$T_j(u)T_j(v)+U_{j-1}(u)U_{j-1}(v)(w-uv)$, using the two
kinds of Chebyshev polynomials. Thus orders zero and one suffice
on realizable triples. We have $F(1,1,1)=4$ and
\[
 15F(u,u,1)+5=2G(u)+6\eta(u)+\eta(u)^2.
\]
One can take $q=4$. On $[-1,s]$ we have $|G(u)|\le
5(1+s)/(1-s)<10$, and $-c|G(u)|\le\eta(u)\le0$
for $c=(2/3)^4$. Thus the right side is at most
$(-2+10c^2)|G(u)|$. On distinct triples,
\[
 5F=\Sy[G(u)-2\eta(u)+\eta(u)\eta(v)]
 \le(-1+2c+10c^2)\Sy[|G(u)|]\le0.
\]
The pentagon attains the bound.

To see strictness at any smaller ceiling, apply the separation
argument of Lemma~\ref{lem:separate} on the compact domain of
realizable circle triples, using just orders zero and one.
A measure passing the tests through degree seven with $L\ge5Z$
would have equality throughout the integrated certificate.
The strict signs above then force every off-diagonal value to
be $-a$. Three such values are impossible, since $1-2a<0$
is an eigenvalue of their Gram matrix. Only the corner and
the three repeated faces remain, so $Y=3L-2Z$. On the support,
$\delta$ agrees with a linear polynomial. The order-zero tests
on $1,\delta$ give $L^2\le YZ$, hence
$(L-Z)(L-2Z)\le0$. Together with $L\ge5Z$ this forces
$Z=L=Y=0$. The separation argument now gives a strict bound.

The same degree also gives a direct strict certificate.
For $-1\le s'<s$ and $\Delta=s-s'$, put $D_{\rm circ}=(1-s)(1+a)^2$.
The mixed slack of Section~\ref{sec:tighten} holds here with
$c_1=(2-10c^2)/D_{\rm circ}$. On realizable triples $u+v+w\ge-3/2$
by squaring the sum of the vectors. Thus
$\Sy[(u+a)^2]\ge(a-1/2)^2$ since $a>1/2$. On the smaller
domain the preceding estimate for $5F$ gives
\[
 F\le-\frac{(1-2c-10c^2)\Delta(a-1/2)^2}{D_{\rm circ}}.
\]
Use the correction of Section~\ref{sec:tighten} with the
absolute value of this upper bound in place of $c_2\Delta^3$.

The restriction to realizable triples matters.
The usual normalized transverse polynomials of order two and
above are undefined in dimension one. Requiring their deletion
while testing all positive semidefinite $3$ by $3$ Gram matrices
would change the problem. For example, at $(s,s,s)$ both
remaining orders are nonnegative, and vanishing there would
force $F(s,s,1)=0$, in conflict with the mixed sign test.
This completes the proof of Theorem~\ref{thm:main}.

\section{Rigidity and quantitative rounding}\label{sec:rigid}

We give a quantitative version of the trace argument of
\ccite{Theorem~1.3}. No certificate or graph existence assumption
is needed here. Even when the putative graph parameters are not
known to be integers, a sufficiently close code determines an
actual graph on its labels. We then use the support of the errors to
obtain a linear error bound.

We use infinitesimal rigidity in the sense of \cite{Rigidity}.
Every tangent velocity field with nonpositive first variation
of the inner products at the contacts must come from an
infinitesimal rotation. See \cite{Stability} for stability via
polynomial bounds.

\begin{theorem}\label{thm:rigidity}
Let $d,n$ be integers with $d\ge2$, $n>2d$, and let $s$ be the
positive root of \eqref{eq:rowthreshold}. Put
\[
 \mu=n/d,\quad t=1-s,\quad r=t+ns,\quad h=\mu-t,\quad
 b=s+h/r,\quad k=r/b,\quad \nu=(h-t)/b .
\]
Let $X$ have $n$ unit columns in $\R^d$, with Gram matrix
$G'=X^\T X$. Suppose the total excess over ordered pairs satisfies
\[
 \mathcal E:=\sum_{i\ne j}(G'_{ij}-s)_+\le10^{-12}/n.
\]
Then a connected
triangle-free strongly regular graph with parameters $(n,k,0,\nu)$
exists, with $k>\nu>0$. Its least eigenvalue has multiplicity $d$.
We can choose its labeling and its normalized least-eigenvalue
embedding $Y$ so that, writing $G=Y^\T Y$,
\[
 \sqrt\mu\,\fn{X-Y}\le\fn{G'-G}\le4\mathcal E .
\]
Thus if no such graph exists then $\rho(d,n)>s+10^{-12}n^{-3}$.
All the embeddings of Theorem~\ref{thm:main} are
infinitesimally rigid.
\end{theorem}

The graph is unique within the stated error on the given labels,
since changing an edge changes an entry by $b>n^{-1/3}$
by \eqref{eq:rigscale}, larger than twice the error. The theorem
allows different codes to produce nonisomorphic graphs.
In fact, a code at ceiling $s+\xi$, $\xi\ge0$, has
$\mathcal E\le n(n-1)\xi$. In the absence of a graph this gives
\[
 \rho(d,n)\ge s+\frac{10^{-12}}{n^2(n-1)}>s+\frac{10^{-12}}{n^3},
\]
even if we take an infimum over all labeled tuples of unit vectors.

\subsection{Controlling the spectrum}
Here $n\ge5$. At $s=3/4$, we have $r^3\ge27n^3/64$ and
$dh^3<n^3/d^2\le n^3/4$. Thus at the root we have
$t>1/4$. Write $j=n-2d\ge1$. Since $h>1+j/d$,
\[
 r^3\ge d(1+j/d)^3-(d+j-1)\ge3,\quad
 \frac{r^3}{h^3}\ge d-\frac{d+j-1}{(1+j/d)^3}
 \ge d-\frac{d}{(1+1/d)^3}>\left(\frac{10}9\right)^3 .
\]
The subtracted fraction decreases with $j$, and the last lower
bound before the strict inequality increases with $d$, by
concavity of $1-(1+x)^{-3}$ for $x\ge0$. Thus $r-h>r/10$,
$r-t>r/4$. Put $\Delta=h-t$. By \eqref{eq:edgeid}, valid
algebraically also for $d=2$ and $s>1/2$,
\begin{equation}\label{eq:rigscalar}
 D_0:=\Delta b=\frac{(r-t)(r+h)}n\ge\frac{r^2}{4n},
 \qquad rb=th+D_0 .
\end{equation}
Further useful relations are
\begin{equation}\label{eq:rigscale}
 r^3\le dh^3\le nh^2,\qquad
 d^{-1/3}\le h/r<b<2,\qquad k/n\le\min\{1,b\}.
\end{equation}
Indeed $r/n\le(h/r)^2$ and $r\le n$. Also
$r-b\ge(n-2)s\ge3(r-1)/4>1/4$, so $k>1+1/8$.

Write $\varepsilon=\mathcal E$, $u=\sqrt{2n\varepsilon}\le2\cdot10^{-6}$
and put
\[
 C=tI+sJ-G',\qquad N=(-C)_+,\qquad e=\one/\sqrt n .
\]
Here the positive part is entrywise. The diagonal of $C$ vanishes
and $\sum_{ij}N_{ij}=\varepsilon$. Let $B$ be the total absolute
value of the negative ordered triangle terms
$C_{ij}C_{jk}C_{ki}$ in $\tr C^3$. Charging each to at least one
negative factor gives
\begin{equation}\label{eq:negtri}
 B\le3\sum_{ij}N_{ij}(|C|^2)_{ij}\le12n\varepsilon ,
\end{equation}
where $|C|$ takes entrywise absolute values before the matrix
square. We used $|C_{ij}|\le2$. We will improve this estimate by
controlling the second moment of the points.

The eigenvalues of $C$ can be listed as
$\theta,t^{[n-d-1]},z_1,\ldots,z_d$ with
$r\ge\theta\ge t\ge z_1\ge\cdots\ge z_d$. Indeed, on
$\one^\perp$ the quadratic form is bounded above by $tI$ and
on $\ker X$ it is bounded below by $tI$. Also
$C\preceq tI+sJ$. For unit $w$,
\[
 |w^\T Cw|\le |w|^\T(C+2N)|w|\le\theta+2\varepsilon .
\]
Write $\delta=r-\theta$. Since $\tr C=0$,
$\sum_i(z_i+h)=\delta$. In particular
\[
 -\theta-2\varepsilon\le z_d\le-h+\delta/d\le-h+\delta/2 ,
 \qquad r+\theta-2h\ge-4\varepsilon .
\]

We expand the cubic trace at the lower node $-h$.
Using \eqref{eq:rowthreshold} and
$(z+h)^2(2h-z)=-z^3+3h^2z+2h^3$ gives
\begin{align}
 -\tr C^3&=\sum_i(z_i+h)^2(2h-z_i)+\delta A_0,\label{eq:rigtransfer}\\
 A_0&=r^2+r\theta+\theta^2-3h^2
 =(r-h)^2+(r+\theta-2h)(\theta+2h).\notag
\end{align}
Thus $A_0\ge r^2/100-12r\varepsilon\ge r^2/200$.
As $2h-z_i>h$ and $-\tr C^3\le B$, we get
$\delta\le200B/r^2\le 2400\cdot10^{-12}$.
Substitution into $A_0=3(r^2-h^2)-3r\delta+\delta^2$ gives
$A_0\ge r^2/2$, since $h<9r/10$. Hence
\begin{equation}\label{eq:prescale}
 \tr C^3\le0,\qquad \delta\le 2B/r^2,\qquad
 \sum_i(z_i+h)^2\le B/h .
\end{equation}

\subsection{Two moments and a quadratic residual}
Write $m=X\one$, $U=XX^\T-\mu I_d$ and let $v$ be a unit
$\theta$-eigenvector. For $\alpha=e^\T v$ evaluation of
$C\preceq tI+(r-t)ee^\T$ on $v$ gives
$(r-t)(1-\alpha^2)\le\delta$. Resolving $e$ along $v$ and its
orthogonal complement gives
\[
 \norm{Xe}^2=r-e^\T Ce
 \le\delta+(2r+2\varepsilon)(1-\alpha^2).
\]
Consequently
\begin{equation}\label{eq:rigfirst}
 s\norm m^2=(r-t)\norm{Xe}^2\le4r\delta\le8B/r,\qquad
 s\sqrt n\,\norm m\le3\sqrt B .
\end{equation}
Next expand $\tr C^2$ in terms of $G'$ and again in terms of
the eigenvalues. Subtracting the common reference value
$r^2+(n-d-1)t^2+dh^2$ gives
\[
 \fn U^2-2s\norm m^2
 =\sum_i(z_i+h)^2-2(r+h)\delta+\delta^2 .
\]
Here $\tr G'=n$ and $\tr(G'^2)=n\mu+\fn U^2$. By
\eqref{eq:prescale} and \eqref{eq:rigfirst},
\[
 \fn U^2\le17B/h,\qquad
 \fn U\le5\sqrt{B/h}<2\cdot10^{-5},\qquad
 \norm X_{\op}^2\le\mu+\fn U\le3h .
\]
The numerical estimate uses \eqref{eq:negtri}.

Now $D_0=s(ns+\mu)$ by \eqref{eq:rigscalar}. The terms in $J$ therefore
cancel in the expansion
\[
 R:=(C-tI)(C+hI)-D_0J
   =X^\T U X-s\big((X^\T m)\one^\T+\one(X^\T m)^\T\big).
\]
Using unit column lengths for the maximum norm and
$\norm X_{\op}^2\le3h$ for the Frobenius norm gives
\begin{equation}\label{eq:rigpoly}
 \begin{aligned}
 \norm R_{\max}&\le5\sqrt{B/h}+6\sqrt{B/n}\le12\sqrt{B/h},\\
 \fn R&\le(15+6\sqrt3)\sqrt{hB}\le30\sqrt{hB}.
 \end{aligned}
\end{equation}
The maximum norm denotes the largest absolute entry.

\subsection{Concentration of the excess}
On the support of $N$ we have
$(C^2)_{ij}=D_0+\Delta N_{ij}+R_{ij}$.
The entries of $|C|^2-C^2=2(N|C|+CN)$ have absolute value
at most $8\varepsilon$, since the entries of $|C|$ are at most two.
Use $D_0\le2r^2/n$, $\Delta<r$ and \eqref{eq:rigpoly} in
the first inequality of \eqref{eq:negtri}. We obtain
\[
 B\le6\varepsilon r^2/n+27r\varepsilon^2+
      36\varepsilon\sqrt{B/h}.
\]
The last term is at most $B/8+2592\varepsilon^2/h$.
As $n\varepsilon\le10^{-12}$ and $r,h>1$, the two pure
$\varepsilon^2$ terms sum to at most $\varepsilon r^2/n$.
The positive triangle terms total at most $B$ by
\eqref{eq:prescale}. Therefore
\begin{equation}\label{eq:rigtriangle}
 \sum_{ij}|C_{ij}(C^2)_{ij}|\le2B,\qquad
 B\le8\varepsilon r^2/n=4r^2u^2/n^2 .
\end{equation}
Since $h\le rb=b^2k$ and $r\le nb^2$, \eqref{eq:rigpoly} now gives
\begin{equation}\label{eq:rigsmall}
 \fn R\le60rb\sqrt k\,u/n,\qquad
 \norm R_{\max}\le24b^2u .
\end{equation}

\subsection{Rounding to an actual graph}
Set $A_{ij}=1$ if $C_{ij}\ge b/2$ and $A_{ij}=0$ otherwise.
For every position, including the zero diagonal,
\begin{equation}\label{eq:rigedge}
 \Delta|C_{ij}-bA_{ij}|
 \le |R_{ij}|+\frac2b|C_{ij}(C^2)_{ij}|.
\end{equation}
Indeed for $i\ne j$ put $x=C_{ij}$. Then
$(C^2)_{ij}=\Delta(b-x)+R_{ij}$. For $x\ge b/2$ the
inequality follows from $2x/b\ge1$. For $x<b/2$ multiply
$\Delta(b-x)\le|(C^2)_{ij}|+|R_{ij}|$ by $|x|/(b-x)$.
This ratio is at most one even when $x<0$, and $1/(b-x)\le2/b$.

Taking the Euclidean norm in \eqref{eq:rigedge} and using
\eqref{eq:rigtriangle}--\eqref{eq:rigsmall} gives
\begin{equation}\label{eq:rigcoarse}
 \begin{aligned}
 \eta:=\fn{C-bA}
 &\le\frac b{D_0}\left(\frac{60rb\sqrt k\,u}n+
                      \frac{16r^2u^2}{n^2b}\right)\\
 &\le\frac{240bu}{\sqrt k}+\frac{64u^2}n
 \le \frac{241bu}{\sqrt k}.
 \end{aligned}
\end{equation}
Here $D_0\ge r^2/(4n)$ and $\sqrt k\le k\le nb$.
Likewise $\Delta\norm{C-bA}_{\max}\le24b^2u+16b^3u^2\le25b^2u$.
As $(C^2)_{ii}=rb+R_{ii}$, each row of $C$ has norm at most
$b\sqrt{k+24u}$. The corresponding row of $bA$ has norm at
most this plus $\eta$, so both norms are at most $2b\sqrt k$.
Cauchy--Schwarz gives
$\norm{C^2-b^2A^2}_{\max}\le4b\sqrt k\,\eta$. Substitute $bA$
in the defining equation for $R$ and use $D_0=b^2\nu$,
$th=b^2(k-\nu)$. It follows that
\[
 \norm{A^2+\nu A-(k-\nu)I-\nu J}_{\max}
 \le(24+4\cdot241+25)u<1/64.
\]
The diagonal counts are all a single integer $K\ge2$ since
$k>9/8$. Edges have zero common neighbors and distinct
nonadjacent pairs have a common count $V$. Taking two neighbors
of a vertex shows $V>0$, and $k-\nu=th/b^2>1/16$ gives $K>V$.
This proves connectedness and excludes complete bipartite graphs.

It remains to identify the multiplicity and the parameters.
The matrix $M=tI+sJ-bA$ differs from $G'$ by Frobenius norm
$\eta<1/100$. The range of $G'$ has dimension $d$, with
eigenvalues at least $\mu-\fn U>1$ there. On the least
eigenspace of $A$, the eigenvalue of $M$ exceeds $t>1/4$.
On its orthogonal complement $M\preceq tI$, since the other
restricted eigenvalue of $A$ is positive and $|r-bK|\le b/64$
on constants. If the least eigenspace had dimension above $d$,
it would meet $\ker G'$ nontrivially. If smaller, its complement
would meet the range of $G'$ nontrivially. Both alternatives
contradict the norm estimate.

Apply \eqref{eq:graphpar} to $A$ with the actual parameters $K,V$,
denoting the resulting scalars by primes. The trace equation
holds for $s'$ by triangle-freeness, so $s'=s$ by uniqueness.
Then $b'=s'+(\mu-t')/(t'+ns')=b$, giving $K=k$, $V=\nu$
and restricted eigenvalues $p=t/b$, $-\ell=-h/b$.
Thus $G=M$ is the Gram matrix of the normalized embedding and
$\fn{G'-G}=\eta$.

\subsection{A contact estimate}
Set $P=G/\mu$, $Q=I-P$, and write $A=A_G$. Thus $P$ projects
onto the least eigenspace. Put
\[
 D=A+\ell I,\quad g=(p+\ell)^{-1},\quad
 \sigma=(k-p)/n=\nu/(k+\ell),\quad \gamma=g\nu .
\]
Then $Q=g(D-\sigma J)$ and $DQ=QD=D$. We will use
\[
 0<2\sigma<1,\quad \sigma k,\ \sigma^2n\le\nu,\qquad
 \tfrac32<\ell\le k,\quad k\le\ell^2,\quad k+\ell\le n .
\]
Indeed $n=1+k+k(k-1)/\nu\ge2k+1$ and $\sigma n=k-p$.
The positive root $\ell$ of $x^2-\nu x-(k-\nu)=0$ lies between
$3/2$ and $k$, since $\nu\ge1$ and $k-\nu\ge1$. In particular
$\ell^2=k+\nu(\ell-1)\ge k$.

\begin{lemma}\label{lem:contact}
Let $H=E+W$ be symmetric with zero diagonal, with $E$ supported
on nonedges and $W$ on edges. Set $T=\sum_{ij}|E_{ij}|$ and
$\tau=\fn{QHQ}$. Then
\[
                         \fn H\le\tfrac95 T+2\sqrt n\,\tau.
\]
\end{lemma}
\begin{proof}
Set $X_0=\fn W$, $y=W\one$ and $Z=QHQ$. We estimate
$\ip{QWQ}{W}_{\mathrm F}$ in two ways. Expanding $Q=I-P$
and dropping $\fn{PWP}^2$ gives
\begin{equation}\label{eq:intl1}
 \ip{QWQ}{W}_{\mathrm F}
 \ge 2\tr(QW^2)-X_0^2=\gamma X_0^2-2g\sigma\norm y^2 .
\end{equation}
Here $\tr(AW^2)=0$ by triangle-freeness and $\ell-p=\nu$.

For the upper estimate we need entries of $QWQ$ at distinct
nonadjacent $i,j$. Write $u_i$ for the entrywise square of
column $i$ of $Q$. Cauchy--Schwarz on ordered edges gives
\[
 |(QWQ)_{ij}|\le X_0\sqrt{u_i^\T A u_j},\qquad
 g^{-2}u_i=a e_i+c A_i+\sigma^2\one ,
\]
where $A_i$ is column $i$ of $A$, $a=\ell^2-2\ell\sigma\ge0$
and $c=1-2\sigma$. Since $(A^2)_{ij}=\nu$ and
$(A^3)_{ij}=\nu(k-\nu)$,
\begin{align*}
 g^{-4}u_i^\T A u_j
 &= 2a(c\nu+\sigma^2k)+c^2\nu(k-\nu)
       +2c\sigma^2k^2+\sigma^4nk\\
 &\le 2\ell^2\nu+\nu k(c+\sigma)^2
 \le \tfrac94\nu^2(\ell+p)^2 .
\end{align*}
The first inequality uses $\sigma k,\sigma^2n\le\nu$.
For the second, $k=\ell p+\nu\le\ell p+\ell
\le2\ell p+\ell^2/4$ since $\ell p=k-\nu\ge1$.
It follows that $|(QWQ)_{ij}|\le\tfrac32\gamma X_0$, whence
\[
 \ip{QWQ}{W}_{\mathrm F}
 =\ip{Z}{W}_{\mathrm F}-\ip{QWQ}{E}_{\mathrm F}
 \le X_0\tau+\tfrac32\gamma X_0 T .
\]

We control $y$ by taking the diagonal of $DHD=DZD$.
Triangle-freeness gives $\diag(AWA)=0$, so
$\diag(DWD)=2\ell y$. Wherever $E_{ij}\ne0$, the weights
$D_{ri}D_{rj}$ are zero or one and sum to $\nu$ over $r$.
Thus $\diag(DED)$ has largest absolute entry at most $T$
and sum of absolute entries at most $\nu T$. Also
\[
 \norm{\diag(DZD)}^2\le(k+\ell)^2
 \sum_{r,i,j}D_{ri}D_{rj}Z_{ij}^2
 \le(k+\ell)^2(k+\ell^2)\tau^2 .
\]
Indeed the weights for fixed $r$ sum to $(k+\ell)^2$, and
$(D^2)_{ij}\le k+\ell^2$ by Cauchy--Schwarz on columns.
Using $(x-y)^2\le2x^2+2y^2$ we obtain
\[
 \frac{2\norm y^2}{k+\ell}
 \le\frac{\nu T^2}{\ell^2(k+\ell)}
       +\frac{(k+\ell)(k+\ell^2)}{\ell^2}\tau^2
 \le T^2/5+2n\tau^2 ,
\]
where $\ell(k+\ell)>5$.

Finally let $z=\sqrt n\,\tau$. We have $\tau/\gamma\le z$, since
\[
 n\nu^2-(p+\ell)^2=k\nu^2+(k^2-k+4)\nu-4k\ge(k-2)^2 .
\]
Combining the last estimates with \eqref{eq:intl1} gives
$X_0^2\le(3T/2+z)X_0+T^2/5+2z^2$. Hence
$(X_0-13T/8-2z)(X_0+T/8+z)\le0$ and $X_0\le13T/8+2z$.
By symmetry and the zero diagonal, $|E_{ij}|\le T/2$.
Now $\fn H^2=X_0^2+\fn E^2\le X_0^2+T^2/2$
and $(13/8)^2+1/2<(9/5)^2$.
\end{proof}

For any such $H$ we have, with $A'=J-I-A$,
\begin{equation}\label{eq:rigcontact}
 \sum_{i,j} E_{ij}=\tr(A'H)
 =\tr\big((A'-(\ell-1)I)QHQ\big)
\end{equation}
by $A'P=(\ell-1)P$ and $\tr H=0$.
For an infinitesimal motion of $Y$ with velocities $V$ take
$H=Y^\T V+V^\T Y$. Then $\diag H=0$, $QHQ=0$ and
$E_{ij}\le0$. Thus $E=0$ by \eqref{eq:rigcontact}, and
$H=0$ by Lemma~\ref{lem:contact}. As $Y^\T$ is injective,
$\ker Y\subseteq\ker V$. Hence $V=RY$ and spanning gives
$R^\T=-R$. This includes the pentagon.

\subsection{Linear stability and alignment}
Let $H=G'-G$, split as in Lemma~\ref{lem:contact}, and put
$\xi=\tr(QHQ)=\fn{XQ}^2$. Since $QHQ=QG'Q\succeq0$, we have
$\fn{QHQ}\le\xi$. Moreover,
\begin{equation}\label{eq:rigmoment}
 \eta^2=\fn U^2+2\mu\xi .
\end{equation}
Indeed $\tr(G'^2)=n\mu+\fn U^2$, $\tr(G^2)=n\mu$ and
$\tr(G'G)=\mu(n-\xi)$. Thus $\xi\le\eta^2/(2\mu)$.

Since $\ip{G}{H}_{\mathrm F}=-\mu\xi$, $\diag H=0$ and $G\one=0$,
substituting $G=tI+sJ-bA$ gives
\[
 \sum_{i,j}E_{ij}=(1-s/b)\norm m^2-(\mu/b)\xi\ge-(\mu/b)\xi.
\]
The sum of the positive entries of $E$ is at most $\varepsilon$.
Hence $T\le2\varepsilon+(\mu/b)\xi$. By the contact estimate,
\[
 \eta\le\tfrac{18}5\varepsilon+
       \left(\frac9{10b}+\frac{\sqrt n}{\mu}\right)\eta^2
 \le\tfrac{18}5\varepsilon+\frac{3\sqrt k}b\eta^2 .
\]
For the last step, use $p=t/b$, $b<2$, $\mu>2$ and
\[
 n/k=2+1/k+p+(p^2-1)/\nu\le5/2+p+p^2\le13/b^2.
\]
By \eqref{eq:rigcoarse} the quadratic coefficient times $\eta$ is
at most $723u<0.002$. We conclude that $\eta\le4\varepsilon$.

To align the coordinates put $Z=XP$. By \eqref{eq:rigmoment},
$\fn U\le\eta<1/100$ and $\xi\le\eta^2/(2\mu)$, so
\[
 \fn{ZZ^\T-\mu I_d}
 =\fn{U-(XQ)(XQ)^\T}\le\fn U+\xi<\mu/2 .
\]
The eigenvalues $a_i$ of $ZZ^\T$ are therefore greater than
$\mu/2$. Set $Y=\sqrt\mu\,(ZZ^\T)^{-1/2}Z$. Then $YY^\T=\mu I_d$.
Since $YP=Y$ and $P$ has rank $d$, the rows of $Y$ span the
range of $P$. Thus $Y^\T Y=\mu P=G$, as required.

In an orthonormal eigenbasis the rows of $Z$ have lengths
$\sqrt{a_i}$, and the corresponding rows of $Y$ are their
positive multiples of length $\sqrt\mu$. Since
$(\sqrt{a_i}+\sqrt\mu)^2\ge2\mu$, we have
\[
 2\mu\fn{Z-Y}^2
 =2\mu\sum_i(\sqrt{a_i}-\sqrt\mu)^2
 \le\sum_i(a_i-\mu)^2
 \le 2\fn U^2+2\xi^2 .
\]
Finally $\fn{X-Y}^2=\fn{Z-Y}^2+\xi$ by orthogonality.
Using $\xi\le\mu$ and \eqref{eq:rigmoment} gives
$\mu\fn{X-Y}^2\le\fn U^2+2\mu\xi=\eta^2$.

\subsection{A consequence for steep pair potentials}\label{sec:steep}
Retain the scalar parameters of Theorem~\ref{thm:rigidity}.
For a nonnegative, nondecreasing, convex potential $V$ on $[-1,1)$
and $n$ distinct unit vectors in $\R^d$ with Gram matrix $G'$, put
\[
 \mathcal F_V(X)=\sum_{i\ne j} V(G'_{ij}),\qquad
 F_* = n(n-1-k)V(s)+nkV(s-b).
\]
The formal value $F_*$ makes sense even if the parameters are
infeasible. Indeed $-1<s-b<0$ and $0<k<n-1$ since
$(n-1)br-r^2=(n-1)(\mu-1)-1>0$.

\begin{corollary}\label{cor:steep}
Suppose $V$ is twice differentiable on $(-1,1)$, with
\[
 V'(s)\ge2\cdot10^{12}n^3 V(s)>0,\qquad
 V''(x)\ge10^{12}n^3 V'(s)\quad(s\le x<1).
\]
If $\mathcal F_V(X)\le 2n^2V(s)$, there is an embedding as
in Theorem~\ref{thm:rigidity} with Gram matrix $G$ such that
\[
 \mathcal F_V(X)\ge F_*+10^{10}n V'(s)\fn{G'-G}^2 .
\]
Consequently whenever the graph exists, the global minimizers
are exactly the embeddings of all graphs with these parameters,
up to orthogonal transformations and relabeling. If no such graph
exists then every configuration has energy greater than $2n^2V(s)$.
\end{corollary}

\begin{proof}
Put $q=V'(s)$ and $z=10^{12}n^3$. By convexity at $s$ and
nonnegativity elsewhere, $\mathcal F_V(X)\ge q\mathcal E$,
whence $\mathcal E\le10^{-12}/n$. Apply
Theorem~\ref{thm:rigidity} and put $H=G'-G$.

Let $c+\lambda y$ interpolate $V'(y)$ at $s-b$ and $s$.
Since $s-b<0<s$ and $0\le V'(s-b)\le q$, we have
$c\ge0$ and $0\le\lambda\le q/b\le nq$.
For $-1\le x<1$ and $y$ either node,
\[
 V(x)-V(y)\ge(c+\lambda y)(x-y)+\tfrac12zq(x-s)_+^2.
\]
For $x\le s$ use the tangent at $y$. For $x>s$ the tangent at
$s$ dominates that at $y$, and the curvature bound supplies the
quadratic term.

Sum over ordered pairs $i\ne j$ with $x=G'_{ij}$ and $y=G_{ij}$.
The embedding is a centered tight frame, so
$\sum(x-y)\ge0$ and $\sum(x^2-y^2)\ge0$.
Indeed the first moment including the diagonal is the squared
norm of the vector sum, and the second is
$n^2/d+\fn{XX^\T-(n/d)I}^2$. The diagonals cancel.
Using $2y(x-y)=x^2-y^2-(x-y)^2$ and Cauchy--Schwarz gives
\[
 \frac{\mathcal F_V(X)-F_*}{q}
 \ge\frac{z}{2n^2}\mathcal E^2-\frac n2\fn H^2
 \ge\left(\frac{10^{12}}{32}-\frac12\right)n\fn H^2 .
\]
Finally $F_*<n^2V(s)$, and equal Gram matrices determine
configurations up to an orthogonal transformation.
\end{proof}

In particular, for every real $L\ge4\cdot10^{12}n^3$ the
corollary applies to the three potentials
\[
 V(x)=\exp(Lx),\qquad V(x)=(1+x)^L,\qquad V(x)=(1-x)^{-L}.
\]
Indeed $V'(s)/V(s)\ge L/2$, $V''(s)/V'(s)\ge(L-1)/2$ and
$V''$ is nondecreasing in each case. The first and last are
Gaussian and Riesz potentials of the Euclidean distance up to
positive constant factors, with Riesz exponent $2L$.

For instance this applies to the Hoffman--Singleton, Gewirtz
and \(M_{22}\) codes of sizes \(50,56,77\). All competitors in
the prescribed ambient dimension are allowed. Compare
\cite[arXiv version, Theorem~7.11]{BCD}, which treats a wider class of potentials
when competitors satisfy a lower bound on inner products.
For the pentagon and the configurations of sizes \(16\) and \(100\)
the sharp-configuration theorem of Cohn and Kumar
\cite[Table~1 and Theorem~1.2]{CK} already gives universal
optimality. For the Petersen code the Riesz problem has also
been studied across the full parameter range. Cohn, G\'omez-Serrano, Kryvonos, Liehr and Taylor
\cite{PetersenEnergy} report that the Petersen code uniquely minimizes
Riesz energy up to congruence for ten points on $\mathbb S^3$ at
exponents greater than two, with a tie at two. Our estimate concerns a common explicit threshold
and a quantitative gap in Gram distance.

\appendix
\section{Lower degrees at small parameters}\label{sec:small}
For the parameters $p=1,2$ we give separate low-degree
certificates as a check on the general construction.

Substitution in $k\le d$ gives
\[
 d-k=\frac{(\ell-1)(p^2+2p-\ell)k}{\nu(\ell+p)},
\]
so $\ell\le p^2+2p$. For $p=1$ this leaves $\ell=2,3$,
and for $p=2$ it leaves $3\le\ell\le8$. The value $\ell=5$
at $p=2$ gives nonintegral $d=143/7$, and $\ell=7$ gives
nonintegral $n$. The six surviving integer possibilities are
listed in Table~\ref{tab:small}. This argument uses no
classification of graphs.

\begin{table}[ht]
\caption{Low degrees and terminal boxes in the first sign check.}\label{tab:small}
\centering
\begin{tabular}{rrrrrccrr}
\hline
$p$&$\ell$&$k$&$n$&$d$&$-a$&$s$&Degree&Boxes\\
\hline
1&2&3&10&4&$-2/3$&$1/6$&4&20\\
1&3&5&16&5&$-3/5$&$1/5$&4&13\\
2&3&7&50&21&$-3/7$&$1/21$&5&22\\
2&4&10&56&20&$-2/5$&$1/15$&5&30\\
2&6&16&77&21&$-3/8$&$1/12$&4&18\\
2&8&22&100&22&$-4/11$&$1/11$&4&15\\
\hline
\end{tabular}
\end{table}

\subsection{Six rational certificates}
Here are full instructions for checking Table~\ref{tab:small}.
The matrices, stored as fractions in \texttt{small.json},
have only 23 or 36 upper triangular entries in total per case.
Write $r$ for the degree in the table and $C_i$ for the Chebyshev
polynomial of the first kind of degree $i$ evaluated at
$(2u+1-s)/(1+s)$. Put
\[
 P(u)=(u-s)(u+a),\qquad D(u)=P(u)/P(1).
\]
Take the polynomial lists in the following order.
\begin{align*}
 b_0&=\left(D-1/n,\ u-D+\frac{1-D}{n-1},\
           ((u-1)P C_i)_{0\le i\le r-3}\right)^{\T},\\
 b_1&=(C_i)_{0\le i\le r-1}^{\T},\\
 b_2&=\left(1,\ (P C_i)_{0\le i\le r-4}\right)^{\T}.
\end{align*}
Read a record as $n,r$ followed by a list of upper triangles of
symmetric matrices $H_j$, $j=0,1,2$, in increasing column order
and within each column increasing row order. Set
\[
 F(u,v,w)=\sum_{j=0}^2\Sy\left[b_j(u)^{\T}H_j b_j(v)Q_j(u,v,w)\right].
\]
Every entry of $b_0$ has zero sum for the distribution with masses
$1,k,n-1-k$ at $1,-a,s$. The entries of $b_2$ take equal values on
the two off-diagonal shells.

We found the entries by semidefinite programming and imposed the
equalities over $\mathbb Q$. With $h_0(u)=(s-u)(u+a)^2$, all six
tables satisfy
\begin{equation}\label{eq:rational}
\begin{aligned}
 H_j&\succ0\quad (0\le j\le2),& F(1,1,1)&=n-1,\\
 3F(u,u,1)&\le -1-h_0(u)/34,&
 F(u,v,w)&\le-\Sy[h_0(u)]/34.
\end{aligned}
\end{equation}
The last line holds on the full interval and cube, respectively.
Positive definiteness is checked by successive rational Schur
complements. To check the signs, split the interval at $-a$ and
map each resulting interval affinely to $[0,1]$, with $-a$
corresponding to zero. Permute the coordinates so that the
three resulting variables are nonincreasing. Thus it suffices
to substitute
\[
 (u,v,w)=(-a+e_1 x,\,-a+e_2 xy,\,-a+e_3 xyz),
 \quad e_i\in\{a-1,s+a\},\quad x,y,z\in[0,1].
\]
Symmetry permits sorting. All eight substitutions include their boundary.

In each variable expand the $i$th power with Bernstein coefficients
$\binom ji/\binom Di$, $0\le j\le D$, choosing $D$ at least
the degree in that variable. Nonnegative coefficients suffice.
Otherwise bisect by de Casteljau averaging, cycling through the
variables. With common positive denominators, \texttt{checksmall.py}
uses integer arithmetic on 118 terminal boxes of depth at most six.
The second check, \texttt{independent.py}, uses interpolation and a
different covering.
A third check in \texttt{six.py} and Lean gives the stronger
cube bound
\[
 F(u,v,w)\le-\Sy[h_0(u)]/34-(s-u)(s-v)(s-w)/100
\]
by homogeneous expansion on 80 tetrahedra. Thus the correction
in Section~\ref{sec:tighten} applies with $c_1=1/34$ and $c_2=1/100$.
At every smaller ceiling the objective is strictly below $n$
within the same degree limit. At $s$ the embedding of any graph
with the stated parameters attains $n$. For any code of size
$n$ at $s$, equality in the repeated terms of
\eqref{eq:rational} forces all products to be $-a$ or $s$.
Both occur since $n>d+1$.

\clearpage
\section*{Verification and disclosure}
Two independent integer expansions check the coefficients in
Lemma~\ref{lem:two}. The supplement also contains the six optional
rational certificates in Appendix~\ref{sec:small} with three
implementations of the finite sign tests.
Run \texttt{python3 -B checks/run.py} with Python 3.10
or newer, using the standard library. No conic solver is needed.
Optional scripts verify further identities in Section~\ref{sec:poly},
the circle case, scalar estimates for rigidity and the same six
certificates via two further changes of basis.
The Lean proofs start with the hypotheses of Theorem~\ref{thm:main},
construct the embedding and establish the certificate and strict
bound, including the circle case. They also prove
Lemma~\ref{lem:separate}, Remark~\ref{rem:nocut}, uniqueness of
the orbit measure in Proposition~\ref{prop:rowreduced} for both
polynomial cutoffs, Theorem~\ref{thm:rigidity},
Lemma~\ref{lem:contact} and Corollary~\ref{cor:steep}.
The proof of the corollary includes the three stated families
of potentials. For the appendix, Lean verifies the parameter list,
positive definiteness, the change of basis, the signs, strict
improvement and equality conditions at the indicated degrees.
See \texttt{CLAIMS.md} for the scope of each check.

This work was prepared with substantial assistance
from OpenAI Codex for mathematical exploration, proof development,
computation, formalization, exposition, literature checks and verification.
Separate AI-assisted derivations and implementations served as
internal checks. No external peer review is implied.

\end{document}